\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An upper bound of 2√2 for the three-dimensional sofa problem in a snake-shaped corridor},
  pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ZENODODOI}{10.5281/zenodo.23716060}
\newcommand{\REPOURL}{https://github.com/tejasvi/snake-sofa-bound/tree/v3}

\begin{document}

\title[The sofa problem in a snake-shaped corridor]{An upper bound of $2\sqrt{2}$ for the three-dimensional sofa problem in a snake-shaped corridor}
\author{Tejasvi Singh Tomar}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\urladdr{\href{https://orcid.org/0000-0003-4668-3639}{https://orcid.org/0000-0003-4668-3639}}

\begin{abstract}
The moving sofa problem in a snake-shaped corridor, posed by O'Rourke and by Georgiev, G\'omez-Serrano, Tao and Wagner, asks for the largest volume of a connected body that can be moved through a corridor of unit-square cross-section with two turns that are far apart, one in the $x$--$y$ plane and one in the $y$--$z$ plane. The largest reported body has volume at least $1.8558404$, and Tang obtained upper bounds for this problem, the best of which is $3.4083$. We prove by hand that the largest volume is at most $2\sqrt2$ whenever the straight section between the turns is longer than $2+\sqrt2$. The main new tool is a sharp bound: two infinite tubes of unit-square cross-section whose axes make an angle~$\theta$ meet in volume at most $1/\sin\theta$. With it, Hammersley's argument for the planar moving sofa problem carries over to three dimensions. The same argument gives explicit bounds for shorter straight sections; these and the main bound have also been proved in Lean~4 with Mathlib.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The moving sofa problem, posed by Moser in 1966 \cite{Mos66}, asks for the largest area of a connected planar region that can be moved around a right-angled corner in a hallway of unit width. Two years later Hammersley \cite{Ham68} proved that the area is at most $2\sqrt2$. In 1992 Gerver \cite{Ger92} constructed a region of area $2.2195\ldots$; Kallus and Romik \cite{KR18} later lowered the upper bound to $2.37$ with the help of a computer, and Baek \cite{Bae24} has given a proof that Gerver's region is optimal. Romik \cite{Rom18} extended Gerver's method and found, in closed form, a candidate for the variant in which the region must turn both ways.

In 2016 O'Rourke \cite{ORo16} posed a three-dimensional version. A corridor of unit-square cross-section has an entry arm parallel to the $x$-axis, a middle arm parallel to the $y$-axis and an exit arm parallel to the $z$-axis. The first turn lies in the $x$--$y$ plane and the second in the $y$--$z$ plane. Georgiev, G\'omez-Serrano, Tao and Wagner \cite[Problem~6.64]{GGTW25} ask for the largest volume $C_{6.64}$ of a connected bounded set that can pass continuously through such a corridor when the two turns are far apart. The code that accompanies \cite{GGTW25} uses a straight section of length $4$ between the turns \cite[Definition~2.1]{Tan26a}. The authors of \cite{GGTW25} report a body of volume at least $1.81$. Tang \cite{Tan26b} reports one of volume at least $1.8558404$, certified with the same code. Tang \cite{Tan26a} also proved upper bounds: for a straight section of length $M$, the bound $4.2862$ for $M\ge2.61$ is proved by hand, while the best bound, $3.4083$ for $M>2.2$, rests on a branch-and-bound computation in double precision.

We define the corridor $K_M$ and passages in Section~\ref{sec:setup} and write $V^*(K_M)$ for the supremum of the volumes of compact connected sets that pass through $K_M$.

\begin{theorem}\label{thm:main}
For every $M>2+\sqrt2$, we have $V^*(K_M)\le 2\sqrt2$.
\end{theorem}

The bound $2\sqrt2=2.8284\ldots$ does not depend on $M$. It therefore holds for each reading of ``far apart'' with $M>2+\sqrt2$, including $M=4$. In the notation of \cite{GGTW25}, where the bodies are bounded connected sets, it gives $C_{6.64}\le2\sqrt2$ by Remark~\ref{rem:readings}, which also treats other readings of the problem. Since the proof does not use the second turn, the bound also holds for a corridor with one turn (Corollary~\ref{cor:oneturn}).

\subsection*{The method}
The body starts in the entry arm, so at each time it lies in a moving copy of the infinite tube $\R\times[0,1]^2$, which we call its \emph{entry tube}. Our proof adds two steps to the first-crossing argument of Tang \cite{Tan26a}. First, we prove that two infinite tubes of unit-square cross-section whose axes make an angle $\theta$ meet in volume at most $1/\sin\theta$ (Lemma~\ref{lem:twotube}). This bound, sharp for every $\theta$, is the bound conjectured in \cite[Remark~8.1]{Tan26a}. Second, we combine it with Tang's argument, which looks at the first time at which the body reaches a given height in the middle arm. We take the plane $y=3+\sqrt2$; this plane must cut the straight section, which is why Theorem~\ref{thm:main} assumes $M>2+\sqrt2$. Unless the volume is less than $\sqrt2$, the axis of the entry tube makes the angle $\pi/4$ with the middle arm, and hence, since the arms are perpendicular, an angle of at least $\pi/4$ with the entry arm, at some time up to that first time (Section~\ref{sec:proof}). The body then lies in the union of the entry arm and the middle arm, where Lemma~\ref{lem:twotube} bounds the parts of the body in the two arms by $\sqrt2$ each.

This is Hammersley's argument in three dimensions: in the plane, after a rotation by $\pi/4$ the sofa lies in a strip of width one that makes the angle $\pi/4$ with both arms of the hallway, and this strip meets each arm in area at most $\sqrt2$ \cite[Section~2]{KR18}; Figure~\ref{fig:strip} shows the corresponding position in three dimensions. Section~\ref{sec:limits} shows that, in three dimensions as in the plane, the information used at this one time cannot give a bound below $2\sqrt2$: a tube whose axis makes the angle $\pi/4$ with the middle arm can meet the first two arms in volume exactly $2\sqrt2$ (Proposition~\ref{prop:relax}). A smaller bound needs more information, such as the positions of the body at several times, which Kallus and Romik combine in the plane \cite{KR18}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9]
\fill[gray!12] (-3.6,0)--(1,0)--(1,4.4)--(0,4.4)--(0,1)--(-3.6,1)--cycle;
\draw (-3.6,0)--(1,0)--(1,4.4) (0,4.4)--(0,1)--(-3.6,1);
\begin{scope}
\clip (-3.6,-0.5) rectangle (1.8,4.4);
\draw[dashed] (-1.5,-0.5)--(3.4,4.4);
\draw[dashed] (-2.9142,-0.5)--(1.9858,4.4);
\end{scope}
\fill[gray!45] (-2.4142,0)--(-1,0)--(0,1)--(-1.4142,1)--cycle;
\fill[gray!45] (0,1)--(1,2)--(1,3.4142)--(0,2.4142)--cycle;
\node at (-1.2071,0.5) {$\sqrt2$};
\node at (0.5,2.2071) {$\sqrt2$};
\node[above right] at (-3.6,1) {\small entry arm};
\node[left] at (0,3.9) {\small middle arm};
\end{tikzpicture}
\caption{The cross-section $z=\mathrm{const}$, $0\le z\le1$, of the first two arms of the corridor (light) and of the tube of Proposition~\ref{prop:relax} whose axis makes the angle $\pi/4$ with both arms (between the dashed lines). The tube meets each arm in a parallelogram of area $\sqrt2$ (dark), and so in volume $\sqrt2$.}\label{fig:strip}
\end{figure}

Section~\ref{sec:more} applies the same argument to shorter straight sections; together with Theorem~\ref{thm:main}, the resulting bounds improve those of \cite{Tan26a} for every $M>\sqrt2$ outside the interval $(2.2,2.26)$ (Table~\ref{tab:compare}). Section~\ref{sec:open} states the open questions, and Appendix~\ref{sec:lean} describes a formalization of the main results in Lean~4 with Mathlib.

\section{The corridor and passages}\label{sec:setup}

We write $e_x,e_y,e_z$ for the standard basis of $\R^3$ and $\vol$ for Lebesgue measure. For $c\in\R$ we write $\{y\le c\}$ for the half-space $\{p\in\R^3:p\cdot e_y\le c\}$, and similarly for other inequalities.

\begin{definition}\label{def:corridor}
Let $M>0$. The \emph{corridor} is $K_M=S_X\cup S_Y\cup S_Z$, where
\[
S_X=(-\infty,0]\times[0,1]\times[0,1],\quad S_Y=[0,1]\times[0,1+M]\times[0,1],\quad S_Z=[0,1]\times[1+M,2+M]\times[0,\infty).
\]
\end{definition}

The cube $[0,1]^3$ is the first corner, where the corridor turns from the $x$-direction into the $y$-direction. The cube $[0,1]\times[1+M,2+M]\times[0,1]$ is the second corner, where it turns into the $z$-direction. Between the corners lies a straight section of length $M$. These are the corridors of \cite[Definition~2.1]{Tan26a}. Other choices of the directions of the turns give images of $K_M$ under reflections, which preserve volumes and passages.

For $c\ge0$ we put
\[
S_Y(c)=[0,1]\times[0,c]\times[0,1],\qquad W_c=[0,1]\times\{c\}\times[0,1].
\]
We also use the infinite tubes $X=\R\times[0,1]\times[0,1]$ and $Y=[0,1]\times\R\times[0,1]$. Since $S_X\subseteq\{y\le1\}$, $S_Y\cap\{y\le c\}=S_Y(c)$ and $S_Z\subseteq\{y\ge1+M\}$, we have
\begin{equation}\label{eq:low}
K_M\cap\{y\le c\}=S_X\cup S_Y(c)\subseteq X\cup Y\qquad(1\le c<1+M).
\end{equation}
In particular, $K_M\cap\{y\le1\}=(-\infty,1]\times[0,1]\times[0,1]\subseteq X$.

A \emph{rigid motion} is a map $g(p)=Rp+v$ with $R\in SO(3)$ and $v\in\R^3$. The rigid motions form the group $SE(3)$, which we view as a subset of $\R^{3\times3}\times\R^3$.

\begin{definition}\label{def:passage}
A \emph{body} is a nonempty compact connected set $B\subset\R^3$. A \emph{passage} of $B$ through $K_M$ is a continuous map $t\mapsto g_t$ from $[0,1]$ to $SE(3)$ such that the sets $B_t=g_t(B)$ satisfy
\begin{enumerate}[label=(\roman*)]
\item\label{p:in} $B_t\subseteq K_M$ for all $t\in[0,1]$,
\item\label{p:start} $B_0\subseteq S_X$,
\item\label{p:end} $B_1\subseteq S_Z$.
\end{enumerate}
We write $V^*(K_M)$ for the supremum of $\vol(B)$ over all bodies $B$ that have a passage through $K_M$.
\end{definition}

This is the weak traversal of \cite[Definition~2.2]{Tan26a}. There a body must also have positive volume, which does not change $V^*(K_M)$.

\begin{remark}[Other readings]\label{rem:readings}
The proof of Theorem~\ref{thm:main} uses the conditions \ref{p:start} and \ref{p:end} only in the weaker forms
\begin{enumerate}[label=(\roman*$'$)]
\setcounter{enumi}{1}
\item\label{p:start2} $B_0\subseteq K_M\cap\{y\le1\}$,
\item\label{p:end2} $B_1$ meets $\{y\ge1+M\}$.
\end{enumerate}
The theorem therefore holds for each notion of passage that implies \ref{p:in}, \ref{p:start2} and \ref{p:end2}. Stronger conditions on the end positions, such as $B_1\subseteq S_Z\cap\{z\ge1\}$ or the fixed start and end positions in the code of \cite{GGTW25} (see \cite[Remark~2.3]{Tan26a}), are of this kind. If a bounded connected set $E$ passes, then its closure is a body that passes with the same motion, because $K_M$, $S_X$ and $S_Z$ are closed. Its volume is at least the outer measure of $E$. Similarly, if $E$ passes through the interior of $K_M$, with the interiors of $S_X$ and $S_Z$ as start and end regions, then its closure passes through $K_M$.
\end{remark}

\section{Two tubes}\label{sec:tubes}

We first bound the volume of the intersection of two tubes with unit-square cross-sections.

\begin{definition}\label{def:tube}
A \emph{tube} is a set
\[
T=\bigl\{\rho+\lambda e+af_1+bf_2:\ \lambda\in\R,\ |a|\le\tfrac12,\ |b|\le\tfrac12\bigr\},
\]
where $(e,f_1,f_2)$ is an orthonormal basis of $\R^3$ and $\rho\in\R^3$. The line $\rho+\R e$ is the \emph{axis} of $T$, the vector $e$ is an \emph{axis direction}, and the unit square $Q=\{af_1+bf_2:|a|,|b|\le\frac12\}$ in the plane $e^\perp$ is the \emph{cross-section}. The \emph{angle} between two tubes with axis directions $e$ and $e'$ is the angle $\theta\in[0,\pi/2]$ between their axes, so that $\cos\theta=|e\cdot e'|$.
\end{definition}

Each $p\in\R^3$ can be written uniquely as $p=\rho+\lambda e+\xi$ with $\lambda\in\R$ and $\xi\in e^\perp$. In this decomposition, $p\in T$ if and only if $\xi\in Q$; here $\rho$ lies on the axis and $Q$ is centred at $0$. Rigid motions map tubes to tubes. The sets $X$ and $Y$ are tubes with axis directions $e_x$ and $e_y$.

\begin{lemma}\label{lem:chord}
Let $Q$ be a unit square centred at $0$ in a plane, and let $m,n$ be orthonormal vectors in this plane. For $b\in\R$ let $\ell(b)$ be the length of the interval $\{a\in\R:am+bn\in Q\}$. Then $\int_\R\ell(b)^2\,db\le1$, with equality if and only if $m$ is parallel to a side of $Q$.
\end{lemma}

\begin{proof}
Let $\gamma(x)=\area(Q\cap(Q+x))$ for $x$ in the plane. For $\xi=am+bn$, the set of $r\in\R$ with $\xi-rm\in Q$ is an interval of length $\ell(b)$. By Tonelli's theorem,
\[
\int_\R\gamma(rm)\,dr=\int_\R\int\one_Q(\xi)\,\one_Q(\xi-rm)\,d\xi\,dr=\int\one_Q(\xi)\,\ell(\xi\cdot n)\,d\xi=\int_\R\ell(b)^2\,db.
\]
Let $d_1,d_2$ be unit vectors along the sides of $Q$, and let $\kappa\ge\sigma\ge0$ be the numbers $|m\cdot d_1|$ and $|m\cdot d_2|$ in decreasing order. Then $\kappa^2+\sigma^2=1$, so $\kappa\ge1/\sqrt2$. Since $\gamma(x)=(1-|x\cdot d_1|)_+(1-|x\cdot d_2|)_+$, and since $1-r\sigma\ge1-\sigma/\kappa\ge0$ for $0\le r\le1/\kappa$, we get
\[
\int_\R\gamma(rm)\,dr=2\int_0^{1/\kappa}(1-r\kappa)(1-r\sigma)\,dr=\frac1\kappa-\frac{\sigma}{3\kappa^2}.
\]
This is at most $1$ if and only if $3\kappa(1-\kappa)\le\sigma$. If $\sigma=0$, then $\kappa=1$ and equality holds. If $\sigma>0$, then $1-\kappa=\sigma^2/(1+\kappa)$, so the inequality becomes $3\kappa\sigma\le1+\kappa$. It holds strictly, because $3\kappa\sigma\le\frac32(\kappa^2+\sigma^2)=\frac32<1+\frac1{\sqrt2}\le1+\kappa$.
\end{proof}

\begin{lemma}\label{lem:twotube}
Let $T$ and $T'$ be tubes at angle $\theta\in(0,\pi/2]$. Then
\[
\vol(T\cap T')\le\frac1{\sin\theta}.
\]
Equality holds if and only if both tubes have a pair of faces orthogonal to the unit normal $n$ of the plane spanned by their axis directions, and $T$ and $T'$ have the same orthogonal projection to the line $\R n$.
\end{lemma}

\begin{proof}
Write $T=\{\rho+\lambda e+\xi:\lambda\in\R,\ \xi\in Q\}$ and $T'=\{\rho'+\lambda e'+\xi:\lambda\in\R,\ \xi\in Q'\}$ as in Definition~\ref{def:tube}. Let $n=e\times e'/|e\times e'|$, where $|e\times e'|=\sin\theta>0$, and put $m=n\times e$ and $m'=n\times e'$. Then $(e,m,n)$ and $(e',m',n)$ are orthonormal bases, and $m\cdot m'=e\cdot e'$. Let $\ell$ and $\ell'$ be the functions of Lemma~\ref{lem:chord} for $Q$ with $(m,n)$ and for $Q'$ with $(m',n)$.

We slice by the planes $P_g=\{p:p\cdot n=g\}$, $g\in\R$. A point $p\in P_g$ has the form $\rho+\lambda e+am+bn$ with $b=g-\rho\cdot n$, so $p\in T$ if and only if $(p-\rho)\cdot m$ lies in an interval of length $\ell(g-\rho\cdot n)$. Similarly, $p\in T'$ if and only if $(p-\rho')\cdot m'$ lies in an interval of length $\ell'(g-\rho'\cdot n)$. Since the unit vectors $m$ and $m'$ lie in the plane $n^\perp$ and $|m\cdot m'|=\cos\theta$, the map $p\mapsto(p\cdot m,p\cdot m')$ from $P_g$ to $\R^2$ is affine with Jacobian $\sin\theta$, and
\[
\area(T\cap T'\cap P_g)=\frac{\ell(g-\rho\cdot n)\,\ell'(g-\rho'\cdot n)}{\sin\theta}.
\]
We integrate over $g$ and apply the Cauchy--Schwarz inequality and Lemma~\ref{lem:chord}:
\[
\vol(T\cap T')=\frac1{\sin\theta}\int_\R\ell(g-\rho\cdot n)\,\ell'(g-\rho'\cdot n)\,dg\le\frac1{\sin\theta}\Bigl(\int_\R\ell^2\Bigr)^{1/2}\Bigl(\int_\R\ell'^2\Bigr)^{1/2}\le\frac1{\sin\theta}.
\]
If equality holds, then $\int\ell^2=\int\ell'^2=1$, since both integrals are at most $1$ and the product of their square roots is $1$. Lemma~\ref{lem:chord} then shows that $m$ is parallel to a side of $Q$. Then $n$ is parallel to the other side, so $T$ has a pair of faces orthogonal to $n$, and $\ell$ is the indicator function of $[-\frac12,\frac12]$. The same holds for $T'$. Equality in the Cauchy--Schwarz inequality then forces $\rho\cdot n=\rho'\cdot n$. Conversely, under these conditions the integral equals $\int_\R\one_{[-1/2,1/2]}(g-\rho\cdot n)\,dg=1$.
\end{proof}

\begin{remark}\label{rem:twotube}
Tang \cite[Lemma~7.1]{Tan26a} proves the bound $\sqrt2/\sin\theta$. Equality holds in Lemma~\ref{lem:twotube}, for example, for $X$ and the tube $\{p:|p\cdot(-\sin\theta,\cos\theta,0)|\le\frac12,\ 0\le p\cdot e_z\le1\}$. Their intersection is the product of a parallelogram of area $1/\sin\theta$ with $[0,1]$.
\end{remark}

\section{Proof of the main theorem}\label{sec:proof}

In this section we fix $M>0$, a body $B$, and a continuous map $t\mapsto g_t$ from $[0,1]$ to $SE(3)$ that satisfies \ref{p:in}, \ref{p:start2} and \ref{p:end2}. We write $g_t(p)=R_tp+v_t$ and $B_t=g_t(B)$. Replacing $B$ by $B_0$ and $g_t$ by $g_tg_0^{-1}$ changes neither the sets $B_t$ nor the volume, since $\vol(B_0)=\vol(B)$, so we may assume that $g_0$ is the identity. We include short proofs of Lemmas~\ref{lem:entry}--\ref{lem:tilt}, which are due to Tang \cite{Tan26a}.

\subsection{The entry tube and the height}

\begin{lemma}[{\cite[Lemmas~3.2 and~3.3]{Tan26a}}]\label{lem:entry}
\begin{enumerate}[label=(\alph*)]
\item For each $t\in[0,1]$, the set $B_t$ lies in the tube $T_t=g_t(X)$, whose axis direction is $w_t=R_te_x$. The function $\mu(t)=|w_t\cdot e_y|$ is continuous on $[0,1]$, with $\mu(0)=0$.
\item The function $h(t)=\max\{p\cdot e_y:p\in B_t\}$ is continuous on $[0,1]$, with $h(0)\le1$ and $h(1)\ge1+M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \ref{p:start2}, $B=B_0\subseteq K_M\cap\{y\le1\}\subseteq X$. Hence $B_t=g_t(B)\subseteq g_t(X)$. The rotation part $R_t$ of $g_t$ maps the axis direction $e_x$ of $X$ to $w_t$. The map $t\mapsto w_t$ is continuous, with $w_0=e_x$ because $R_0$ is the identity.

(b) For $p\in B$ and $t,t'\in[0,1]$ we have $|g_t(p)-g_{t'}(p)|\le\|R_t-R_{t'}\|\max_{q\in B}|q|+|v_t-v_{t'}|$, with the operator norm. The right side does not depend on $p$ and tends to $0$ as $t'\to t$, so $|h(t)-h(t')|$ tends to $0$. Finally, $h(0)\le1$ by \ref{p:start2} and $h(1)\ge1+M$ by \ref{p:end2}.
\end{proof}

\subsection{The first crossing}

\begin{lemma}[{\cite[Lemmas~3.4 and~3.5]{Tan26a}}]\label{lem:event}
Let $1<c<1+M$, and let $\tau=\min\{t\in[0,1]:h(t)\ge c\}$.
\begin{enumerate}[label=(\alph*)]
\item The minimum exists, and $B_t\subseteq S_X\cup S_Y(c)$ for all $t\in[0,\tau]$.
\item The set $B_\tau$ contains a point of $W_c$.
\item If $B_\tau$ meets $\{y\le1\}$, then $B_\tau$ contains a point of $W_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:entry}(b), the set $\{t:h(t)\ge c\}$ is closed and contains $1$, so $\tau$ exists. Since $h(0)\le1<c$, we have $\tau>0$ and $h(t)<c$ for $t<\tau$; by continuity, $h(\tau)=c$. Hence $B_t\subseteq K_M\cap\{y\le c\}$ for $t\le\tau$, which gives (a) by \eqref{eq:low}.

(b) Since $B_\tau$ is compact, some $q\in B_\tau$ has $q\cdot e_y=h(\tau)=c>1$. By (a) and $S_X\subseteq\{y\le1\}$, we have $q\in S_Y(c)$, so $q\in W_c$.

(c) The sets $A_1=B_\tau\cap\{y\le1\}$ and $A_2=B_\tau\cap\{y>1\}$ are disjoint and nonempty, their union is $B_\tau$, and $A_1$ is closed. Since $B_\tau$ is connected, $A_2$ is not closed, so some point $p\in B_\tau\setminus A_2$ is a limit of points of $A_2$. Then $p\cdot e_y=1$. By (a), the points of $A_2$ lie in $S_Y(c)$, so their $x$- and $z$-coordinates lie in $[0,1]$, and so do those of $p$. Thus $p\in W_1$.
\end{proof}

\subsection{The tilt}

\begin{lemma}[{\cite[Lemma~5.1]{Tan26a}}]\label{lem:tilt}
Let $u>\sqrt2$ and $\mu^*(u)=(u^2-2)/(u^2+2)$. If a tube with axis direction $w$ contains a point $p\in W_1$ and a point $q\in W_{1+u}$, then $|w\cdot e_y|\ge\mu^*(u)$.
\end{lemma}

\begin{proof}
Let $\mu=|w\cdot e_y|$ and $\nu=\sqrt{1-\mu^2}$. Write $d=q-p=(d_x,u,d_z)$ and $r=(d_x^2+d_z^2)^{1/2}$. Then $r\le\sqrt2$, because $p$ and $q$ have $x$- and $z$-coordinates in $[0,1]$. Write the tube as $\{\rho+\lambda w+\xi:\lambda\in\R,\ \xi\in Q\}$. The component $d-(d\cdot w)w$ of $d$ orthogonal to $w$ is the difference of two points of $Q$, a square of diameter $\sqrt2$. Hence $|d|^2-(d\cdot w)^2\le2$. By the Cauchy--Schwarz inequality, $|d\cdot w|\le u\mu+|d_xw_x+d_zw_z|\le u\mu+r\nu$. Since $|d|^2=u^2+r^2$, we get
\[
u^2+r^2-2\le(u\mu+r\nu)^2.
\]
Since $\mu^2+\nu^2=1$, this is equivalent to $(u\nu-r\mu)^2\le2$, and therefore $u\nu\le\sqrt2+r\mu\le\sqrt2\,(1+\mu)$. As $\nu=\sqrt{1-\mu}\sqrt{1+\mu}$ and $1+\mu>0$, we get $u\sqrt{1-\mu}\le\sqrt2\sqrt{1+\mu}$. Squaring gives $u^2(1-\mu)\le2(1+\mu)$, that is, $\mu\ge\mu^*(u)$.
\end{proof}

\begin{remark}\label{rem:tilt}
Lemma~\ref{lem:tilt} is sharp. Let $p=(0,1,0)$, $q=(1,1+u,1)$ and $w=(\nu/\sqrt2,\mu^*(u),\nu/\sqrt2)$ with $\nu=\sqrt{1-\mu^*(u)^2}$. A short computation shows that $|q-p|^2-((q-p)\cdot w)^2=2$, that is, the component of $q-p$ orthogonal to $w$ has length $\sqrt2$. Therefore $p$ and $q$ lie in a tube with axis direction $w$ whose cross-section has this component as a diagonal.
\end{remark}

\subsection{The volume bound}

\begin{proposition}\label{prop:pose}
Let $\sqrt2<u<M$ and $0<s\le\mu^*(u)$. Then
\[
\vol(B)\le\frac1s+\frac1{\sqrt{1-s^2}}.
\]
\end{proposition}

\begin{proof}
Put $c=1+u$, so that $1<c<1+M$, and let $\tau$ be as in Lemma~\ref{lem:event}. Since $\mu^*(u)<1$, we have $s<1$. We first show that $\vol(B)<1/\sqrt{1-s^2}$ or $\mu(\tau)\ge s$.

Suppose that $B_\tau\subseteq\{y>1\}$. By Lemma~\ref{lem:event}(a), and since $S_X$ lies in $\{y\le1\}$, we have $B_\tau\subseteq S_Y(c)\subseteq Y$. Also $B_\tau\subseteq T_\tau$ by Lemma~\ref{lem:entry}(a). If $\mu(\tau)<s$, then the angle $\theta$ between $T_\tau$ and $Y$ satisfies $\cos\theta=\mu(\tau)<s$, so Lemma~\ref{lem:twotube} gives
\[
\vol(B)=\vol(B_\tau)\le\vol(T_\tau\cap Y)\le\frac1{\sin\theta}<\frac1{\sqrt{1-s^2}}.
\]
Suppose now that $B_\tau$ meets $\{y\le1\}$. By Lemma~\ref{lem:event}(b) and (c), the tube $T_\tau$ contains points of $W_1$ and $W_{1+u}$, so Lemma~\ref{lem:tilt} gives $\mu(\tau)\ge\mu^*(u)\ge s$.

It remains to treat the case $\mu(\tau)\ge s$. The function $\mu$ is continuous and $\mu(0)=0<s$, so $\mu(t)=s$ for some $t\in(0,\tau]$. By Lemma~\ref{lem:event}(a) and \eqref{eq:low}, $B_t$ lies in $X\cup Y$ and, by Lemma~\ref{lem:entry}(a), in $T_t$. Let $\theta_x$ and $\theta_y$ be the angles between $T_t$ and the tubes $X$ and $Y$. Then $\cos\theta_y=|w_t\cdot e_y|=s$ and $\cos^2\theta_x=(w_t\cdot e_x)^2\le1-(w_t\cdot e_y)^2=1-s^2$. Hence $\sin\theta_y=\sqrt{1-s^2}>0$ and $\sin\theta_x\ge s>0$, so Lemma~\ref{lem:twotube} gives
\[
\vol(B)=\vol(B_t)\le\vol(T_t\cap X)+\vol(T_t\cap Y)\le\frac1s+\frac1{\sqrt{1-s^2}}.
\]
In both cases, $\vol(B)\le\max\bigl\{1/\sqrt{1-s^2},\ 1/s+1/\sqrt{1-s^2}\bigr\}=1/s+1/\sqrt{1-s^2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $M>2+\sqrt2$, let $B$ be a body with a passage through $K_M$, and let $u=2+\sqrt2$. Then $\sqrt2<u<M$, and
\[
\mu^*(u)=\frac{u^2-2}{u^2+2}=\frac{4+4\sqrt2}{8+4\sqrt2}=\frac1{\sqrt2}.
\]
Since a passage satisfies \ref{p:in}, \ref{p:start2} and \ref{p:end2}, Proposition~\ref{prop:pose} with $s=1/\sqrt2$ gives $\vol(B)\le\sqrt2+\sqrt2=2\sqrt2$.
\end{proof}

\begin{corollary}\label{cor:oneturn}
Let $L=(-\infty,1]\times[0,1]^2\cup[0,1]\times[0,\infty)\times[0,1]$ be the corridor with one turn. Every body that moves inside $L$ by a continuous family of rigid motions from $S_X$ into $[0,1]\times[0,\infty)\times[0,1]$ has volume at most $2\sqrt2$.
\end{corollary}

\begin{proof}
Condition \ref{p:end2} only asks the body to reach the far end of the middle arm. Take $M>2+\sqrt2$ at least the largest height that the body reaches during the motion, and then push the body in the direction $e_y$ until its top reaches the height $1+M$. The part of $L$ in $\{y\le1+M\}$ lies in $K_M$, so the extended motion satisfies \ref{p:in}, \ref{p:start2} and \ref{p:end2}, and Proposition~\ref{prop:pose} with $u=2+\sqrt2$ and $s=1/\sqrt2$ gives the bound, as in the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Shorter straight sections}\label{sec:more}

We now apply Proposition~\ref{prop:pose} to straight sections of length at most $2+\sqrt2$. For $u>\sqrt2$ put
\[
\Gamma(u)=\frac{u^2+2}{u^2-2}+\frac{u^2+2}{2\sqrt2\,u}.
\]

\begin{corollary}\label{cor:short}
For every $M\in(\sqrt2,2+\sqrt2]$, we have $V^*(K_M)\le\Gamma(M)$.
\end{corollary}

\begin{proof}
Let $B$ be a body with a passage through $K_M$, and let $\sqrt2<u<M$. We apply Proposition~\ref{prop:pose} with $s=\mu^*(u)$. Since $1/s=(u^2+2)/(u^2-2)$ and $1-s^2=8u^2/(u^2+2)^2$, it gives $\vol(B)\le\Gamma(u)$. We let $u$ tend to $M$ and use the continuity of $\Gamma$.
\end{proof}

\begin{remark}\label{rem:short}
\begin{enumerate}[label=(\alph*)]
\item Since $\Gamma(2+\sqrt2)=2\sqrt2$, Theorem~\ref{thm:main} also holds for $M=2+\sqrt2$.
\item The derivative $\Gamma'(u)=-8u/(u^2-2)^2+(u^2-2)/(2\sqrt2\,u^2)$ is negative if and only if $(u^2-2)^3<16\sqrt2\,u^3$, that is, $u^2-2\sqrt2\,u-2<0$, that is, $u<2+\sqrt2$. Thus $\Gamma$ decreases on $(\sqrt2,2+\sqrt2]$. Moreover, $\mu^*$ increases and $\mu^*(2+\sqrt2)=1/\sqrt2$, so Proposition~\ref{prop:pose} allows only $s<1/\sqrt2$ when $M\le2+\sqrt2$. As $1/s+1/\sqrt{1-s^2}$ decreases in $s$ on $(0,1/\sqrt2]$, Corollary~\ref{cor:short} is the best bound that Proposition~\ref{prop:pose} gives for these $M$.
\item Table~\ref{tab:compare} compares Theorem~\ref{thm:main} and Corollary~\ref{cor:short} with the bounds of \cite{Tan26a}. For $M>2$ the comparison rests on $\Gamma(2.26)<3.4083$, on $\Gamma(M)<\Gamma(2)=3+3\sqrt2/4<4.061$ for $2<M\le2.2$, and on the monotonicity of $\Gamma$. For $\sqrt2<M\le2$, both bounds of \cite{Tan26a} exceed $\Gamma(M)$. Indeed, the first term $\sqrt2(u^2+2)/(u^2-2)+(u^2+2)/(2u)$ of the maximum $\Psi(u)$ in \cite[(5)]{Tan26a} equals $\sqrt2\,\Gamma(u)$, so $\Psi\ge\sqrt2\,\Gamma$, and $\Gamma$ decreases. Moreover, $f_{\mathrm T}(u)>\Gamma(u)$ for $u>\sqrt2$: the inequality $(1+\sqrt2)(u+\sqrt2)>\sqrt{u^2+2}$ gives $(1+\sqrt2)\sqrt{u^2+2}/(u-\sqrt2)>(u^2+2)/(u^2-2)$, and $(2\sqrt2-1)u^2>2$ gives $u>(u^2+2)/(2\sqrt2\,u)$. This proves the comparisons in Table~\ref{tab:compare}.
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\hline
straight section & bound of \cite{Tan26a} & our bound\\
\hline
$M>2+\sqrt2$ & $3.4083$ & $2\sqrt2=2.8284\ldots$\\
$2.26\le M\le2+\sqrt2$ & $3.4083$ & $\Gamma(M)\le\Gamma(2.26)<3.4083$\\
$2.2<M<2.26$ & $3.4083$ & $\Gamma(M)$\\
$2<M\le2.2$ & $4.0706$ & $\Gamma(M)<4.061$\\
$\sqrt2<M\le2$ & $f_{\mathrm T}(M)$ and $\inf_{u<M}\Psi(u)$ & $\Gamma(M)$, below both\\
\hline
\end{tabular}
\caption{Upper bounds for $V^*(K_M)$ (Remark~\ref{rem:short}). The bounds of \cite{Tan26a} are those of its Theorem~6.2, its Table~2, and its Remarks~4.4 and~5.6, where $f_{\mathrm T}(u)=u+(1+\sqrt2)\sqrt{u^2+2}/(u-\sqrt2)$ and $\Psi$ is the maximum in \cite[(5)]{Tan26a}.}\label{tab:compare}
\end{table}

\section{Limits of the method}\label{sec:limits}

At the time $t$ in the proof of Proposition~\ref{prop:pose}, the argument uses only that the body lies in $T_t\cap(S_X\cup S_Y(c))$, where $T_t$ is a tube whose axis direction $w$ satisfies $|w\cdot e_y|=s$. The following proposition gives the largest volume that this information allows.

\begin{proposition}\label{prop:relax}
Let $0<s<1$ and $c\ge1+(1+s)/\sqrt{1-s^2}$. The maximum of $\vol(T\cap(S_X\cup S_Y(c)))$ over all tubes $T$ whose axis direction $w$ satisfies $|w\cdot e_y|=s$ exists and equals $1/s+1/\sqrt{1-s^2}$. This value is at least $2\sqrt2$, with equality if and only if $s=1/\sqrt2$.
\end{proposition}

\begin{proof}
For each such tube, $\vol(T\cap(S_X\cup S_Y(c)))\le\vol(T\cap X)+\vol(T\cap Y)\le1/s+1/\sqrt{1-s^2}$, as in the proof of Proposition~\ref{prop:pose}. For the converse, let $\alpha=\arcsin s$, $n_\alpha=(-\sin\alpha,\cos\alpha,0)$ and
\[
T=\{p\in\R^3:\ 0\le(p-e_y)\cdot n_\alpha\le1,\ 0\le p\cdot e_z\le1\},
\]
a tube with axis direction $w=(\cos\alpha,\sin\alpha,0)$. For $p=(x,y,z)$ we have $(p-e_y)\cdot n_\alpha=(y-1)\cos\alpha-x\sin\alpha$. If $p\in T\cap X$, then $0\le y\le1$ and $x\sin\alpha\le(y-1)\cos\alpha\le0$, so $p\in S_X$. If $p\in T\cap Y$, then $0\le x\le1$ and
\[
1\le1+x\tan\alpha\le y\le1+\frac{1+x\sin\alpha}{\cos\alpha}\le1+\frac{1+s}{\sqrt{1-s^2}}\le c,
\]
so $p\in S_Y(c)$. Since $S_X\cup S_Y(c)\subseteq X\cup Y$, the set $T\cap(S_X\cup S_Y(c))$ is the union of the convex sets $T\cap X$ and $T\cap Y$. These meet only in the segment $\{(0,1,z):0\le z\le1\}$, so their union is connected. The set $T\cap X$ is the product of $[0,1]$ with a parallelogram bounded by two pairs of parallel lines at distance $1$ whose normals $e_y$ and $n_\alpha$ make the angle $\alpha$, so its volume is $1/\sin\alpha=1/s$. Similarly, $\vol(T\cap Y)=1/\cos\alpha=1/\sqrt{1-s^2}$. Hence $\vol(T\cap(S_X\cup S_Y(c)))=1/s+1/\sqrt{1-s^2}$. Finally, $s\sqrt{1-s^2}\le\frac12$, so
\[
\frac1s+\frac1{\sqrt{1-s^2}}\ge\frac2{(s\sqrt{1-s^2})^{1/2}}\ge2\sqrt2,
\]
and both inequalities are equalities if and only if $s=1/\sqrt2$.
\end{proof}

For $s=1/\sqrt2$ the condition on $c$ reads $c\ge2+\sqrt2$. The proof of Theorem~\ref{thm:main} uses $c=3+\sqrt2$, so $2\sqrt2$ is the exact value of the relaxation in that proof. More generally, if $s\le\mu^*(u)$, then $(1+s)/\sqrt{1-s^2}=\sqrt{(1+s)/(1-s)}\le\sqrt{(1+\mu^*(u))/(1-\mu^*(u))}=u/\sqrt2<u$, so Proposition~\ref{prop:relax} applies with $c=1+u$. Hence no choice of $u$ and $s$ in Proposition~\ref{prop:pose} leads to a bound below $2\sqrt2$.

\begin{remark}[The plane]\label{rem:plane}
In the plane, Kallus and Romik note that the analogous relaxation for a single angle $\alpha$ of rotation has the value $\sec\alpha+\csc\alpha$ \cite[(12)]{KR18}, whose value $2\sqrt2$ at $\alpha=\pi/4$ is Hammersley's bound. With $s=\sin\alpha$, Proposition~\ref{prop:relax} gives the same value in three dimensions. The tube in its proof is the product of an extremal planar strip with $[0,1]$ (Figure~\ref{fig:strip}).
\end{remark}

\begin{remark}[Several times]\label{rem:several}
Suppose that $\vol(B)>1$. For $t\le\tau$ the set $B_t$ lies in the slab $\{0\le z\le1\}$, which meets a tube with axis direction $\pm e_z$ in volume $1$. So $w_t\ne\pm e_z$ for $t\le\tau$, and hence the angle in $[0,\pi]$ between $e_x$ and the projection of $w_t$ to the $x$--$y$ plane varies continuously in $t$. The analogue of the method of Kallus and Romik uses times $t_1,\dots,t_k\le\tau$ at which this angle takes prescribed values $\alpha_1,\dots,\alpha_k$. Since the sine of this angle is at least $\mu(t)=|w_t\cdot e_y|$, the proof of Proposition~\ref{prop:pose} with $s=\sin\alpha_j$ shows that such times exist when $\mu^*(u)\ge\sin\alpha_j$ and $\vol(B)\ge1/\cos\alpha_j$. At these times the projection of $w_t$ makes the oriented angle $+\alpha_j$ or $-\alpha_j$ with $e_x$. The resulting relaxation takes the supremum, over the signs and over all rigid motions $\varphi_1,\dots,\varphi_k$ whose rotation parts map $e_x$ to vectors with these oriented projected angles, of the largest volume of a connected component of $X\cap\bigcap_j\varphi_j^{-1}(S_X\cup S_Y(c))$.
\end{remark}

\begin{remark}[The second turn]\label{rem:secondturn}
The product of Gerver's sofa \cite{Ger92} with $[0,1]$, whose volume is the area $2.2195\ldots$ of Gerver's sofa, passes through the corridor with one turn of Corollary~\ref{cor:oneturn}. Consequently, no argument that uses only the first turn can give a bound below this area.
\end{remark}

\section{Open questions}\label{sec:open}

The first question is whether relaxations with several times, as in Remark~\ref{rem:several}, lead to a bound below $2\sqrt2$. For two times, with $M=4$ and the angles $+30^\circ$ and $+51^\circ$, the largest value that non-rigorous local searches found is $2.5431\ldots$ (see the README of the repository). The main obstacle to a computer-assisted bound along these lines is the roll of the body about its axis between the times. The second question is how an argument can use the second turn (Remark~\ref{rem:secondturn}).

\appendix
\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} is also proved in Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib}, together with its extensions in Remark~\ref{rem:readings} to motions that satisfy only \ref{p:in}, \ref{p:start2} and \ref{p:end2} and to bounded connected sets. So are Lemma~\ref{lem:tilt}, Proposition~\ref{prop:pose}, Corollary~\ref{cor:short}, Remark~\ref{rem:short}(a) and Proposition~\ref{prop:relax}, and the bounds of Lemmas~\ref{lem:chord} and~\ref{lem:twotube}; Lemmas~\ref{lem:entry} and~\ref{lem:event} and the inclusions of \eqref{eq:low} are proved only as steps of the proof of Proposition~\ref{prop:pose}. Nothing else in the paper is formalized; in particular, the equality cases of Lemmas~\ref{lem:chord} and~\ref{lem:twotube} are not.

The formal definitions are those of Section~\ref{sec:setup} and Definition~\ref{def:tube}, together with $\ell$, $\mu^*$ and $\Gamma$. Lemma~\ref{lem:chord} is stated in coordinates in which $Q=[-\frac12,\frac12]^2$. The measure is Mathlib's Lebesgue measure on $\R^3$. A passage is a continuous map from $[0,1]$ to $\R^{3\times3}\times\R^3$ whose rotation parts lie in $SO(3)$ and which satisfies \ref{p:in}--\ref{p:end}. The quantity $V^*(K_M)$ is the supremum, in $[0,\infty]$, of the volumes of the nonempty compact connected sets that have a passage. A bounded connected set need not be measurable, so for such sets the bound is stated for the outer measure. As a check that these definitions admit passages, a further theorem shows that $V^*(K_M)\ge1$ for $M>0$: the unit cube passes by translations.

All these theorems depend only on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The Lean files, for Lean~4 version \texttt{v4.35.0-rc3} and Mathlib commit \texttt{c55e6e786f49}, are in the repository given below, whose README gives the Lean name of each of these statements and describes how the proofs were checked.

\section*{Data availability}
The proofs in Sections~\ref{sec:setup}--\ref{sec:limits} use no computer. The Lean files of Appendix~\ref{sec:lean}, numerical checks of the lemmas and of the constants of Section~\ref{sec:more}, and the exploratory code behind Remark~\ref{rem:several} are archived at \href{https://doi.org/\ZENODODOI}{doi:\ZENODODOI} and available at \url{\REPOURL}.


\begin{thebibliography}{99}
\bibitem{Bae24} J.~Baek, \emph{Optimality of Gerver's sofa}, arXiv:2411.19826, 2024.
\bibitem{GGTW25} B.~Georgiev, J.~G\'omez-Serrano, T.~Tao and A.~Z.~Wagner, \emph{Mathematical exploration and discovery at scale}, arXiv:2511.02864, 2025.
\bibitem{Ger92} J.~L.~Gerver, \emph{On moving a sofa around a corner}, Geom. Dedicata \textbf{42} (1992), 267--283.
\bibitem{Ham68} J.~M.~Hammersley, \emph{On the enfeeblement of mathematical skills by ``Modern Mathematics'' and by similar soft intellectual trash in schools and universities}, Bull. Inst. Math. Appl. \textbf{4} (1968), 66--85.
\bibitem{KR18} Y.~Kallus and D.~Romik, \emph{Improved upper bounds in the moving sofa problem}, Adv. Math. \textbf{340} (2018), 960--982.
\bibitem{Mathlib} The mathlib Community, \emph{The Lean mathematical library}, in: Proc. 9th ACM SIGPLAN Int. Conf. Certified Programs and Proofs (CPP 2020), 2020, 367--381.
\bibitem{Mos66} L.~Moser, \emph{Problem 66-11: Moving furniture through a hallway}, SIAM Rev. \textbf{8} (1966), 381.
\bibitem{Lean4} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in: Automated Deduction -- CADE 28, Lecture Notes in Comput. Sci. \textbf{12699}, Springer, 2021, 625--635.
\bibitem{ORo16} J.~O'Rourke, \emph{Sofa in a snaky 3D corridor}, MathOverflow question 246914, 2016, \url{https://mathoverflow.net/q/246914}.
\bibitem{Rom18} D.~Romik, \emph{Differential equations and exact solutions in the moving sofa problem}, Exp. Math. \textbf{27} (2018), 316--330.
\bibitem{Tan26a} Y.~Tang, \emph{An upper bound for the three-dimensional moving sofa problem in a snaky corridor}, arXiv:\allowbreak 2610.14050, 2026.
\bibitem{Tan26b} Y.~Tang, \emph{New certified lower bounds for the moving sofa problem in a three-dimensional snaky corridor}, arXiv:2610.14051, 2026.
\end{thebibliography}
\end{document}